\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype,tikz}
\colorlet{accent}{teal!85!black}
\colorlet{warm}{orange!85!black}
\usepackage[colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{major}{Theorem}

\newcommand{\Q}{\mathbb Q}
\newcommand{\V}{\mathcal V}
\newcommand{\B}{\mathcal B}
\newcommand{\G}{\mathcal G}
\newcommand{\len}{\ell}
\title{Arithmetic Tensor Geometry and Lattice Knots\\[3pt]\large Knot Equivalence, BFACF Filtrations and Spectral Separation}
\author{Makoto Ozawa}
\date{Version 3}
\begin{document}
\maketitle
\begin{abstract}

Three lattice tangles are chosen independently and their closure is tested for the unknot. We realize integer zero-sum tests with a common length for all closures. Even when all cut ranks, the total number of successes and the success counts per input agree, the logarithms of the uniform quantum functionals can differ by an arbitrarily large amount. For a separate family with diagonal target, the planar two-error estimate of arithmetic tensor geometry gives a lower bound tending to $3/2$ on the asymptotic copy ratio. We also retain the component of each closure under BFACF moves with a length cap. Its output matrix can have many repeated columns. For integral approximations with simultaneous norm and divisibility errors, the optimal logarithmic rank per copy equals the Shannon entropy of the component distribution. The same formula holds for dyadic approximations under the two-point estimate. For two inputs the transition to zero rate occurs at their merge height.
\end{abstract}

\section{Introduction}
Choose a tangle in each of three boxes and close the strands by fixed arcs. Which triples give the unknot? One can count the successful completions of each input, or flatten the table across each bipartition and compute its rank. We ask how much these data tell us about the cost of converting one table into another by linear maps on its three input spaces. Length is a potential confounder in a lattice experiment. We keep the length fixed even as we vary the inputs.

\paragraph{Main results.}
Theorem~\ref{realize} realizes additive tests, their block sums and their grouped powers in three boxes. Theorem~\ref{degree} constructs tests with all the statistics above equal and an unbounded logarithmic spectral gap. For the original wire and diagonal pair, Theorem~\ref{conversion} bounds conversion under simultaneous norm and divisibility errors. The bound tending to $3/2$ concerns this pair alone. For a finer experiment, record the component reached under a length cap. Theorem~\ref{entropy} computes the rate with all repetitions retained under a two-point estimate. Proposition~\ref{integral} gives the integral version unconditionally. In particular, two experiments reaching equally many components can have different rates.

\paragraph{Two sources of spectral bounds.}
The distinction between matrix cuts and spectral points belongs to Strassen's asymptotic theory \cite{Str,BCS}. We use the quantum functionals of Christandl, Vrana and Zuiddam \cite{CVZ} for exact separation. The lattice realization imposes geometric and counting constraints on the examples. We state separately what follows from compatible planar systems and the arithmetic estimates of \cite{ATG}. The auxiliary planar distances measure the cost of sharing indices and are independent of the physical distances between boxes. All logarithms are binary.

Two unit squares in perpendicular coordinate planes represent the same knot. If translations alone are identified, no BFACF path between them stays at length four. At length six the boundary of two adjacent faces joins the two states. Thus a classification by knot type forgets a number that the geometry of the move graph remembers.

We study this number, the merge height $\mu(P,Q)$, through arithmetic tensor geometry. At a length cap $L$ assign one basis vector to each component of the move graph. Put the vectors of $P,Q$ side by side to form $C_L$. Before the merger its occupied rows form an identity matrix. Afterwards they form a single row of ones. The arithmetic question is whether the first matrix can behave like the second after taking many copies and permitting two kinds of error.
The edge states are related to the discrete representations of
Lomonaco and Kauffman \cite{LK}. We use the unrestricted BFACF
classification of Janse van Rensburg and Whittington \cite{JW} and
the length-filtered graphs of \cite{Oz}. The linear quotient below
is ordinary degree-zero homology. Our questions are which part of
that quotient a prescribed gluing experiment sees, and which properties
of the resulting rule escape matrix cut ranks.

\subsection{Five formulations of knot equivalence}
Let $P,Q$ be lattice polygons. How much information about a path of
moves survives when we replace it by a linear relation, a rank,
or a cost of approximation? Write $\simeq$ for ambient isotopy.
In the following chain each cap $L$ is finite and at least the
length of both inputs. The right column identifies the result
justifying each successive step.
\[
\begin{array}{r@{\quad}l@{\qquad}l}
 & P\simeq Q & \\
 \iff & \psi(P)\sim_{\rm loc}\psi(Q) & \text{I. Local moves (Thm.~\ref{local})}\\
 \iff & [P]-[Q]\in R_\infty & \text{II. Quotient (Prop.~\ref{basic})}\\
 \iff & \exists L:\operatorname{rank} C_L(P,Q)=1 & \text{III. Rank (Prop.~\ref{ranktest})}\\
 \iff & \exists L:a_L(P,Q)=0 & \text{IV. Spectrum (Prop.~\ref{spectest})}\\
 \iff & \exists L:C_L(P,Q)\text{ is arithmetically trivial}
 & \text{V. Approximation (Thm.~\ref{arith})}
\end{array}
\]
The first step uses BFACF completeness \cite{JW}. Steps II and III
encode connectivity by linear algebra. At step IV every compatible
two-point functional gives the logarithm of rank. For general dyadic approximants, step V uses the two-point estimate of \cite{ATG} to rule out subexponential rank before a merger. For integral approximants ($b_n=0$), step V holds unconditionally by Proposition~\ref{integral}. The least cap in each of III--V is the same merge
height, with value $\infty$ if no cap works.

These are successive descriptions of one classification. In
particular, the last three use the BFACF component basis.
The three-input separation in Theorem~\ref{main} addresses a
different question: what can a planar spectral value detect
when all cut ranks agree?

\paragraph{Limits of the classification.}
The graph supplies the component basis in advance. The final section explains why unrestricted local maps on edge states alone lose even the distinction between a square and a trefoil, and formulates a classification problem using the knot exterior.
\section{Edge states and BFACF relations}
Work with unoriented unrooted simple cubic polygons modulo translation.
Reflections are not quotiented out. For the lattice edge set $E$ use
the algebraic tensor product based at $|0\rangle$, the union over
finite edge sets with vacuum outside. Put
\[
 \psi(P)=\bigotimes_{e\in E}|\mathbf1_{e\in P}\rangle,\qquad
 \widehat L=\sum_{e\in E}|1\rangle_e\langle1|_e .
\]
Each summand acts identically on the other factors. Only finitely many
contribute on a basis state and $\widehat L\psi(P)=\len(P)\psi(P)$.
Take the span of polygon states and identify translates, writing $[P]$
for this basis. Local boxes use actual positions before translation.

An admissible move toggles the boundary of a unit face, replacing one,
two adjacent, or three successive edges by the complementary arc.
The new arc meets the retained polygon only at its ends. The changes
in length are $2,0,-2$. Arbitrary four-bit flips are excluded.
Write $G_L$ for the graph of states of length at most $L$ with these
moves. With $\Q[S]$ the free vector space on $S$, put
\[
 \V_L=\Q[V(G_L)],\quad
 R_L=\langle[P]-[Q]:\{P,Q\}\in E(G_L)\rangle,\quad
 \B_L=\V_L/R_L.
\]
The subscript $\infty$ removes the cap. Use $q_L$ for the quotient
and $\pi_{LM}$ for the induced map when $L\le M$.

\paragraph{Local tensor moves and completeness.}
In cyclic order on a face, allow the replacements
\[
 |1000\rangle\ \longleftrightarrow\ |0111\rangle,\qquad
 |1100\rangle\ \longleftrightarrow\ |0011\rangle
\]
and their cyclic shifts. All outside bits are fixed and the geometric
admissibility condition above is essential. Write $\sim_{\rm loc}$
for finite sequences of these rewrites modulo translation.
As in the diagrammatic Reidemeister theorem (compare \cite{KL}), completeness concerns
finite sequences without an a priori bound on intermediate size.

\begin{theorem}[I. Tensorial BFACF theorem]\label{local}
For any two lattice polygons,
\[
 P\simeq Q\quad\Longleftrightarrow\quad
 \psi(P)\sim_{\rm loc}\psi(Q).
\]
\end{theorem}
\begin{proof}
Each admissible rewrite traces a BFACF move across a face, so it
preserves ambient isotopy. Conversely, by the BFACF theorem
of Janse van Rensburg and Whittington \cite{JW}, isotopic polygons
are joined by a finite sequence of such moves. Recording the four
affected bits at each step gives the required rewrites.
\end{proof}
This is the tensor form of the local-move theorem. Unrestricted
linear maps on the edge factors need not preserve admissibility.

\begin{prop}[II. Tensor quotient classification]\label{basic}
For any two polygons, $P\simeq Q$ if and only if $[P]-[Q]\in
R_\infty$, equivalently $q_\infty[P]=q_\infty[Q]$. This is also
equivalent to $f([P])=f([Q])$ for every linear
$f:\V_\infty\to\Q$ constant on each allowed move.
For the set $\mathcal K$ of unoriented knot types (mirror images are not identified by convention),
\[
 \B_L\cong H_0(G_L;\Q)\cong\Q[\pi_0G_L],\qquad
 \varinjlim_L\B_L\cong\B_\infty\cong\Q[\mathcal K].
\]
Furthermore
\[
 \ker\pi_{L\infty}=(R_\infty\cap\V_L)/R_L,\qquad
 \mu(P,Q)=\min\{L:q_L[P]=q_L[Q]\},
\]
where $\mu(P,Q)$ is the least peak length of a move path. The minimum
ranges over caps containing both states and is infinite for an empty set.
\end{prop}
\begin{proof}
The graph boundary has image $R_L$. Differences telescope along
paths, and summing coefficients separately in each component
annihilates all relations. Every finite relation uses a bounded cap.
Theorem~\ref{local} identifies the unrestricted components with knot
types. Each move-invariant functional kills the relations, and the
linearly extended indicator of a component separates it from every
other component. The first cap at which the classes coincide is
exactly the least peak length of a path.
\end{proof}
The kernel on a nonempty fixed type has dimension one less than its
component count. The length operator generally fails to descend:
a positive move identifies states with different eigenvalues. Length
survives as a filtration. Attaching commuting squares does not change
this calculation.

\paragraph{Two adjacent faces.}
Let $P,Q$ bound unit squares in the $xy$- and $xz$-planes sharing
an edge $e$. Order the seven edges as $e$, the other three of $P$,
then the other three of $Q$. Suppressing vacuum factors gives
\[
 \psi(P)=|1111000\rangle,\qquad \psi(Q)=|1000111\rangle,\qquad
 \psi(H)=|0111111\rangle,
\]
where $H$ bounds the union of the two faces. Figure~\ref{faces}
shows the two moves. At cap four a corner flip would send a vertex
onto the opposite vertex, and a shortening would duplicate the
remaining edge. Thus both squares are isolated. Translations preserve
their planes' directions and the lattice is bipartite, so no cap below
six connects them. Hence $\mu(P,Q)=6$ and $[P]-[Q]$ represents
a nonzero class in $\ker\pi_{4,6}$.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1.55cm,y=1.55cm,>=stealth]
\foreach \i/\lab in {0/P,1/H,2/Q}{
\begin{scope}[shift={({3.25*\i},0)}]
\draw[gray!50,dashed] (0,0)--(1,0)--(1.45,-.36)--(.45,-.36)--cycle (0,0)--(0,1)--(1,1)--(1,0);
\ifnum\i=0 \draw[accent,ultra thick] (0,0)--(1,0)--(1.45,-.36)--(.45,-.36)--cycle;\fi
\ifnum\i=1 \draw[accent,ultra thick] (0,0)--(.45,-.36)--(1.45,-.36)--(1,0);
\draw[warm,ultra thick] (1,0)--(1,1)--(0,1)--(0,0);\fi
\ifnum\i=2 \draw[warm,ultra thick] (0,0)--(1,0)--(1,1)--(0,1)--cycle;\fi
\node at (.72,-.72){$\lab$ ($\ell=\ifnum\i=1 6\else 4\fi$)};
\end{scope}}
\foreach \x/\t in {1.65/+2,4.9/-2}{\draw[->,thick] (\x,.55)--++(1.32,0) node[midway,above]{$\t$};}
\end{tikzpicture}
\caption{Toggle the vertical face and then the horizontal face. The common edge disappears and reappears. \label{faces}}
\end{figure}

\section{Gluing with a component output}\label{filtered}
Take disjoint lattice boxes with prescribed terminal sites, fixed
short collars and exterior connectors of total length $c$, counting
every edge once. In box $i$ take a finite nonempty set $S_i$ of
embedded tangles with the same pairing and no closed components.
Assume the exterior joins the pairings into a single circuit and
meets the boxes only at the terminals. Denote the closure by
$\Gamma(s)$ for $s\in S=\prod_iS_i$. Put
$L_0=c+\sum_i\max_{t\in S_i}\len(t)$. For $L\ge L_0$ define
\[
 \G_L:\bigotimes_i\Q[S_i]\longrightarrow\B_L,\qquad
 \bigotimes_i e_{s_i}\longmapsto q_L[\Gamma(s)] .
\]
This is a tensor with dual input legs and one output leg. Input sets
stay fixed while the ambient graph grows.

\begin{theorem}[Mergers detected by closures]\label{merge}
For $L_0\le L\le M$, $\G_M=\pi_{LM}\G_L$. If $r_L$ is the rank of
the output flattening, then
\[
 r_L=\#\{C\in\pi_0G_L:C\cap\Gamma(S)\ne\varnothing\},
 \qquad
 r_L-r_M=\dim(\operatorname{im}\G_L\cap\ker\pi_{LM}).
\]
For $x,y\in S_i$ let $A_L(x)$ denote the array of outputs over
all other inputs $u$. Then
\[
 \min\{L\ge L_0:A_L(x)=A_L(y)\}
 =\max\{L_0,\max_u\mu(\Gamma(x,u),\Gamma(y,u))\}.
\]
\end{theorem}
\begin{proof}
The transition sends each component basis vector to the basis vector
of the component containing it. The columns of the output matrix are
exactly the basis vectors hit by the experiment, with repetitions.
Rank-nullity on their span gives the difference formula. By
Proposition~\ref{basic}, each pair of entries agrees exactly at caps
reaching its merge height. Take the maximum over the tests.
\end{proof}
\begin{center}
\begin{tikzpicture}[x=1cm,y=.74cm,thick]
\foreach \x/\lab in {0/P,1/Q,2/R,3/S}{
\fill[teal] (\x,0) circle(2pt) node[below,black] {$\lab$};}
\draw[teal] (0,0)--(0,1)--(1,1)--(1,0) (.5,1)--(.5,2)--(2,2)--(2,0)
(1.25,2)--(1.25,3) (3,0)--(3,3);
\foreach \y/\lab in {0/L_0,1/L_1,2/L_2}{
\draw[gray,dotted] (-.4,\y)--(3.4,\y);
\node[left] at (-.4,\y){$\lab$};}
\node[align=left,anchor=west] at (4,1.5)
{$r_{L_0}=4,\quad r_{L_1}=3,\quad r_{L_2}=2$\\[5pt]
$\mu(P,Q)=L_1$\\[3pt]$\mu(P,R)=\mu(Q,R)=L_2$};
\end{tikzpicture}

\small Schematic hierarchy for four closures. Unobserved components
do not contribute to the ranks.
\end{center}

\paragraph{Simultaneous comparisons.}
For a separate illustration of the array criterion,
suppose $L_0=10$ and three external choices give pairwise merge
heights $10,14,12$, respectively. At cap twelve the first and third
entries agree, but the second still distinguishes the inputs.
The first equality of whole arrays occurs at fourteen. These heights
are illustrative data.

\paragraph{Local budgets.}
Allow intermediate tangles outside the input sets, with moves away
from the collars. Give each box a cap $b_i$ containing its inputs
and require $c+\sum b_i\le L$. Replacing an input by another in its
local component induces a path in $G_L$ for every other input choice.
Thus $\G_L$ factors through the tensor product of the spans of the
occupied local components. A local path of peak $b$ from $x$ to $y$
gives
\[
 \max_u\mu(\Gamma(x,u),\Gamma(y,u))
 \le c+b+\sum_{j\ne i}\max_{t\in S_j}\len(t).
\]
A single external test therefore gives a lower bound on the peak
required inside a box. Global paths can cross the cuts. We assume
no relative BFACF completeness theorem inside a fixed box.

\begin{prop}[Removing repeated slices]\label{slices}
For a target $K$ put $T_{\Gamma,K}=e_K^*\G_\infty$. Replacing each
input set by representatives of its occupied local BFACF components
preserves every restriction-monotone spectral functional of this
tensor. The same holds for $\G_L$ under the budget condition above.
\end{prop}
\begin{proof}
The slices identified by the local quotient are identical. Coordinate
selection retains one slice per class, and a linear map repeats these
slices to recover the original array. These are restrictions both ways.
\end{proof}
The output transition may instead identify distinct columns.
Once reduced to the target type, all same-type mergers are invisible.

\section{Equal-length lattice tests and cut ranks}\label{sep}
\subsection{Two spectral conventions}
We use binary logarithms for spectral values and extend scalars to $\mathbb C$. Write $U\preceq V$ if one linear map on each leg sends $V$ to $U$. Products group corresponding legs. In a block direct sum the summands have disjoint index sets in every leg. Write $D(d)=\sum_{i=1}^d e_i\otimes e_i\otimes e_i$, and let $W_{ab}(k)$ share a $k$-valued diagonal index on legs $a,b$ with a fixed vector on the third leg.

\paragraph{Classical calculation.}
For the uniform quantum functional $F=F^{(1/3,1/3,1/3)}$ put $P_{\rm q}=\tfrac32\log_2 F$. A support is free if two different triples agree in at most one position. In a free basis \cite{CVZ},
\[
 F(T)=2^{\max_p (H(p_1)+H(p_2)+H(p_3))/3},
\]
where $p$ ranges over probability laws on the support and $p_i$ are its marginals. In the general upper support functional a minimization over bases is required \cite{Str,SDW}. The quantum functional is restriction-monotone, additive on block sums and multiplicative. In particular $F(D(d))=d$ and $F(W_{ab}(k))=k^{2/3}$.

\paragraph{Planar calculation.}
For a nonempty planar point set $S$ write $\Delta(S)$ for half the
perimeter of its convex hull, taking the distance for two points.
We need the following properties of the nonempty family supplied by
\cite[Theorem~1.1]{ATG}. They specify the hypotheses of
our calculation without requiring a construction of the family.
\begin{enumerate}
\item For $\Delta(S)>0$, $H_S=\Delta(S)\log_2\phi_S$ on nonzero
tensors. The functional $\phi_S$ is zero at zero, one on nonzero
simple tensors, monotone under $\preceq$, multiplicative on products
and additive on block direct sums.
\item Compatibility under extension from $I\subset S$ by trivial
legs means $H_S(V\otimes\mathbf1)=H_I(V)$ for $\Delta(I)>0$.
A diagonal $D_I(a)=\sum_{j=1}^a\bigotimes_{i\in I}e_j$ shared on
$I$ has value $\Delta(I)\log_2 a$ after extension.
\end{enumerate}
For the unit equilateral placement $S$ put $P(T)=\sup H_S(T)$ over the specified compatible systems. We apply additivity to each $\phi_S$ before taking
the supremum. For a unit equilateral triangle $\Delta(S)=3/2$,
whereas a wire on one edge has half-perimeter one. This placement
specifies information costs independently of physical box positions.
The lattice construction and all cut ranks below are unconditional.
We use $P_{\rm q}$ independently of the existence of the systems in \cite{ATG}.

\begin{lemma}[Integer test]\label{twist}
Three finite lists of distinct integers within each list, denoted
$A_i,B_j,C_l$, give a lattice unknot test with entries
$\mathbf1_{A_i+B_j+C_l=0}$.
\end{lemma}
\begin{proof}
Use the integer twists $1+4A_i,4B_j,4C_l$ in series and close
the two strands by joining corresponding ends (the ordinary two-braid closure). The total exponent is
odd, so every output is a knot. Its absolute value is the determinant
of the two-strand torus knot, and exponent $\pm1$ gives an unknot
(see \cite{Rol}). Only $+1$ is possible modulo four.

Use the first coordinate as time. In the transverse plane let
$p=(-1,0)$ and $q=(1,0)$. Start at $p,q$ and advance both strands one
time unit. At times $1,\ldots,6$ move one strand along each listed
segment and keep the other at its current position:
\[
\begin{array}{c|ccc}
 &1&3&5\\ \hline
p\text{ strand}&p\to(-1,1)&(-1,1)\to(1,1)&(1,1)\to q\\
\hline
 &2&4&6\\ \hline
q\text{ strand}&q\to(1,-1)&(1,-1)\to(-1,-1)&(-1,-1)\to p
\end{array}
\]
Advance both one unit between successive times and once after time
six. Subdivide every segment into unit edges. At each time the fixed
point misses the moving segment. To read the sign, tilt each transverse move
slightly forward inside its own time slab, shortening the adjacent
straight intervals accordingly. This is an isotopy relative to the
endpoints since the moving segment misses the stationary point.
The displacement of the strand starting at $q$ from the one starting
at $p$ follows the polygonal path
\[
 (2,0),(2,-1),(2,-2),(0,-2),(-2,-2),(-2,-1),(-2,0).
\]
Its continuous argument changes by $-\pi$. The center of mass is
unconstrained and the relative displacement avoids zero, so this
is one clockwise half twist, which we call positive. Reflection in
the second transverse coordinate reverses the sign.
Denote the resulting blocks by $B_+$ and $B_-$. Both interchange $p,q$ and have duration seven. Add fixed straight collars and two return arcs on opposite sides in the initial plane, outside the boxes. This gives the ordinary braid closure.
\end{proof}

\begin{lemma}[Equal length within each box]\label{pad}
Any finite list of exponents of one parity admits lattice representatives with the same terminal sites, axial duration and edge count.
\end{lemma}
\begin{proof}
Both signs use $7\cdot2$ axial edges and $4+4$ transverse edges. Fix a positive $N$ of the prescribed parity at least the largest absolute exponent. For exponent $m$ concatenate
\[
 B_+^{(N+m)/2} B_-^{(N-m)/2}.
\]
The reflection used to construct the negative block fixes both transverse sites pointwise. Successive blocks meet only at their common terminals. Their signed exponents sum to $m$, their duration is $7N$ and their total length is $22N$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.63cm,y=.63cm,>=stealth]
\foreach \t/\ax/\ay/\bx/\by/\cx/\cy/\col in {
1/-1/0/-1/1/1/0/blue,
2/1/0/1/-1/-1/1/teal,
3/-1/1/1/1/1/-1/blue,
4/1/-1/-1/-1/1/1/teal,
5/1/1/1/0/-1/-1/blue,
6/-1/-1/-1/0/1/0/teal}{
\begin{scope}[shift={({3.55*(\t-1)},0)}]
\draw[gray!42,thin] (-1,-1) grid (1,1);
\node[above] at (0,1.15) {\small $t=\t$};
\fill[black] (\cx,\cy) circle(2.4pt);
\draw[\col,very thick,->,shorten <=2pt] (\ax,\ay)--(\bx,\by);
\draw[\col,thick,fill=white] (\ax,\ay) circle(2pt);
\end{scope}}
\end{tikzpicture}
\caption{Transverse views of the lattice generator in Lemma~\ref{twist}.
The arrow runs from the open circle to the new site. Blue moves the
strand from $p$, teal the strand from $q$. The solid dot marks the
stationary strand. Consecutive panels are separated by one axial step.}
\end{figure}

\begin{major}[Equal-length realization in three boxes]\label{realize}
Call a test additive if its entries are $\mathbf1_{A_i+B_j+C_l=0}$ for integer lists injective within each leg. Additive tests are free and closed under finite block direct sums and grouped tensor powers. Any finite collection of them can be realized using common boxes, terminal sites and exterior connectors. All inputs in box $i$ have length $22N_i$ and all closures across the collection have the same length $L_0=c+22(N_1+N_2+N_3)$.
\end{major}
\begin{proof}
Two indices prescribe the third integer, hence at most one third index. For a direct sum label blocks $0,\ldots,r-1$. If the absolute values in all lists are at most $B$, take integers $Q>3B$, $R>r$ and add the offsets $Qs,QRs,-Q(R+1)s$ on the three legs of block $s$. Different blocks have disjoint labels within each leg. A zero sum with block labels $s,t,u$ forces
$(s-u)+R(t-u)=0$, first by the bound on the residual sum and then $s=t=u$ by reduction modulo $R$. The original test remains in each block.

For a power use lists $\sum_{j=0}^{n-1}M^j A_{i_j}$ and similarly on the other legs, with $M>3B+1$. A vanishing sum forces each digit sum to vanish, by successive reduction modulo $M$ and division by $M$. The same argument for differences proves injectivity. This realizes the grouped power with only three boxes, at the cost of increasing twist lengths. Apply Lemmas~\ref{twist} and~\ref{pad} across the collection. The exponent parities are odd, even and even. Choose each $N_i$ minimally subject to the lemma and count all fixed collars in $c$. The exterior return arcs have length linear in the total duration plus one.
\end{proof}

\begin{theorem}[Spectral separation of lattice closure tests]\label{main}
For every $k\ge2$ put $d=2k+1$. In a common three-box geometry
there are two unknot tests $X,Y$ with $d$ inputs per box and rank
$d$ across every nontrivial cut. The following formulas hold for $P_{\rm q}$, and also for $P$ under the stated planar axioms:
\[
 P(X)=\log k+\tfrac32\log 3,\qquad P(Y)=\tfrac32\log d .
\]
The gap (in either applicable convention) $P(Y)-P(X)$ is positive and unbounded. The tests survive
local BFACF reduction.
\end{theorem}
\begin{proof}
For $Y$ take $M=d+1$ and the lists $i,Mj,-(M+1)l$, with indices
from 1 to $d$. The equation $(i-l)+M(j-l)=0$ forces $i=j=l$.
This gives the diagonal.

For $X$ take $Q=3k+1$. Entries in the three lists have forms
$Qs+u,4Qt+v,-5Qr+w$ respectively. The block labels $s,t,r$ are
chosen independently from $\{1,2,3\}$. For each list use the column
below with its own label. Write $I=\{1,\ldots,k\}$.
\[
\begin{array}{c|ccc|c}
\text{label}&u&v&w&\text{wire}\\ \hline
1&I&-I&\{0\}&12\\
2&\{0\}&I&-I&23\\
3&-I&\{0\}&I&31
\end{array}
\]
Each list has $2k+1$ distinct entries. A zero sum requires
$(s-r)+4(t-r)=0$ since $|u+v+w|<Q$. Hence $s=t=r$.
Within a block, the two nonzero entries must have equal magnitude.
This is the block direct sum of the three indicated wires. Theorem~\ref{realize} realizes both arrays at a common length $O(k^2)$. The maximum absolute twist is $O(k)$ for $X$ and $O(k^2)$ for $Y$.

For each input leg the three blocks contribute ranks $k,k,1$ in
some order, while the diagonal has rank $d$. Full row rank precludes
any repeated slice, so local moves cannot identify distinct selected
inputs. Both $F$ and every compatible $\phi$ take the same value $k^{2/3}$ on
each wire. Additivity gives $\phi(X)=3k^{2/3}$ and $\phi(Y)=d$.
Thus taking the supremum leaves the displayed values unchanged.
Finally $d^3-27k^2=(k-1)^2(8k+1)>0$, and the gap grows as
$\tfrac12\log k+O(1)$.
\end{proof}

At $k=1$ the three one-choice wires form $D(3)$ up to permutations, giving equality. Distinct twists of fixed parity are also distinct relative to the terminals: adding the same exterior twists to both and closing can make their odd exponents positive and distinct, hence their determinants different.

\paragraph{Reading a twist test.}
In Lemma~\ref{twist} take lists $(0,1),(0),(-1,0)$.
With rows indexed by the first list and columns by the third,
the exponent and indicator matrices are
\[
 \begin{pmatrix}-3&1\\1&5\end{pmatrix}
 \quad\longmapsto\quad
 \begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
For example, the lower left entry uses $5+0-4=1$ half-twists.
The upper left closure is a trefoil of one handedness.

\paragraph{The smallest example.}
For $k=2$ one can check the entire construction using the lists
below, before applying the twist transformation of Lemma~\ref{twist}.
\[
\begin{array}{c|rrr}
 & A&B&C\\ \hline
 X&(8,9,14,20,19)&(27,26,57,58,84)&(-35,-71,-72,-104,-103)\\
 Y&(1,2,3,4,5)&(6,12,18,24,30)&(-7,-14,-21,-28,-35)
\end{array}
\]
There are six successful triples for $X$ and five for $Y$. All
three matrix ranks are five in both tests. The gap is
$\tfrac12\log_2(125/108)$. This is separation beyond cut ranks.
Support size already distinguishes these two particular arrays.
With the displayed lists, the common block counts in Lemma~\ref{pad} can be taken as $(81,336,416)$. Every closure then has $18\,326+c$ edges, of which $c$ lie in the fixed connecting pieces.

Figure~\ref{slicesfive} records every input. In $X$, the first
two successes share $l=1$, the next two share $i=3$, and the last
two share $j=5$. Thus the first flattening has five nonempty
rows with disjoint supports in the $(j,l)$ columns. The same check
works for the other two flattenings.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.385cm,y=.385cm]
\foreach \row/\lab/\col in {0/X/warm,1/Y/accent}{
\begin{scope}[shift={(0,{-7.5*\row})}]
\node at (-1.5,2.5){$\lab$};
\foreach \l in {1,...,5}{
\begin{scope}[shift={({7*(\l-1)},0)}]
\draw[gray!45,thin] (0,0) grid (5,5);
\node[above] at (2.5,5){\small $l=\l$};
\ifnum\row=1 \fill[accent] (\l-1,5-\l) rectangle ++(1,1);\fi
\end{scope}}
\ifnum\row=0
\foreach \i/\j/\l in {1/1/1,2/2/1,3/3/2,3/4/3,4/5/4,5/5/5}{
\fill[warm] ({7*(\l-1)+\j-1},{5-\i}) rectangle ++(1,1);}
\fi
\end{scope}}
\end{tikzpicture}
\caption{Each square is a slice at fixed $l$. Rows $i$ run downwards and columns $j$ to the right, starting at one. Filled cells indicate unknots. \label{slicesfive}}
\end{figure}

Write $W_{ab}(2)$ for a two-choice diagonal on legs $a,b$ with
a trivial third leg. After separate basis permutations the three
pairs give the block sum of the first three diagrams in
Figure~\ref{wiresfive}. For each compatible system the equation
$\frac32\log_2\phi(W_{ab}(2))=\log_2 2$ gives $\phi=2^{2/3}$.
Adding these values before taking logarithms yields
\[
 P(X)=\tfrac32\log_2(3\cdot2^{2/3})=3.37744\ldots,\qquad
 P(Y)=\tfrac32\log_2 5=3.48289\ldots .
\]
\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \s/\lab in {0/12,1/23,2/31,3/123}{
\begin{scope}[shift={({3.55*\s},0)}]
\coordinate (a) at (0,0);\coordinate (b) at (2,0);\coordinate (c) at (1,1.732);
\draw[gray!45,dashed] (a)--(b)--(c)--cycle;
\ifcase\s \draw[warm,ultra thick] (a)--(b);\or\draw[warm,ultra thick] (b)--(c);\or\draw[warm,ultra thick] (c)--(a);\or\draw[accent,ultra thick] (a)--(b)--(c)--cycle;\fi
\foreach \p/\t in {a/1,b/2,c/3}{\node[draw,fill=white,circle,inner sep=2pt] at (\p){\small $\t$};}
\node at (1,-.63){\ifnum\s=3 $Y=D(5)$\else $W_{\lab}(2)$\fi};
\end{scope}}
\end{tikzpicture}
\caption{Each edge represents one shared binary choice in a separate summand of $X$. The triangle represents a single five-way choice shared by all three legs of $Y$. \label{wiresfive}}
\end{figure}

\subsection{Which mergers does a finite cap see?}
For either test let $S_U$ be its successful tuples and let $C$ range
over components of $G_L$ of unknot type. With $C^*$ the corresponding
coordinate functional, put $T_{L,C}=C^*\G_L$.
For $L\ge L_0$ the arrays have disjoint supports and
\[
 T_{\Gamma,U}=\sum_C T_{L,C},\qquad
 r_L^U=\#\{C:T_{L,C}\ne0\}
       =\operatorname{rank}(\G_L|_{\Q[S_U]}).
\]
Indeed each successful column has exactly one output component.
Consequently the two spectral values of Theorem~\ref{main} are
already recovered at every admissible cap by summing the arrays
before evaluation. No additivity of $P$ across components is used.
The finer output can change: $1\le r_L^U\le3k$ for $X$ and
$1\le r_L^U\le 2k+1$ for $Y$, by counting successful triples.
For $Y$ each nonempty component array is a diagonal on a subset
of indices, so its spectral value is $\tfrac32\log_2|\operatorname{supp}
T_{L,C}|$. In particular the largest such value lies between
$\tfrac32\log_2(d/r_L^U)$ and $\tfrac32\log_2 d$.

Section~\ref{shannon} gives a nonuniform example for three closed inputs. It does not presume a particular splitting of the successes of $Y$.

Fix any $s_0\in S_U$. By Theorem~\ref{merge} or directly by
component membership, the first cap with $r_L^U=1$ is
\[
 L_U^*=\max\{L_0,\max_{s\in S_U}\mu(\Gamma(s_0),\Gamma(s))\}.
\]
This is finite by \cite{JW}. Whether it exceeds $L_0$ for a particular
padding and routing requires a separate BFACF calculation. The
support counts six and five at $k=2$ are not component counts.

\section{Matching success counts}
For a Boolean test a success is a nonzero entry. The support size counts successes with multiplicity as input triples. These are data in the distinguished tangle basis.

\begin{theorem}[Equal totals]\label{equal}
For $m\ge1$, put $k=4m+1$ and $d=2k+1$. There are additive tests $X_k,Y'_m$ in common boxes with all three ranks $d$ and exactly $3k$ successes each. At the uniform quantum point,
\[
 P_{\rm q}(X_k)=\log k+\tfrac32\log 3,\qquad
 P_{\rm q}(Y'_m)=\tfrac32\log d .
\]
Their difference (second minus first) is positive and grows as $\tfrac12\log k+O(1)$. The ratio tends to $3/2$. For any nonempty planar family satisfying the stated axioms the same asymptotic gap and limiting ratio hold for $P$.
\end{theorem}
\begin{proof}
Keep $X_k=X$ of Theorem~\ref{main}. On $a,b,c\in\{-1,0,1\}$ put $H_{abc}=\mathbf1_{a+b+c=0}$. Its support consists of the six permutations of $(-1,0,1)$ and the origin. Every slice is nonempty and the rows of each flattening have disjoint supports, so all ranks are three. Take
\[
 Y'_m=D(5m+3)\oplus H^{\oplus m}.
\]
Theorem~\ref{realize} applies. Each rank is $5m+3+3m=d$, and there are $5m+3+7m=3k$ successes. Assign probability $1/6$ to each permutation and zero to the origin. All three marginals are uniform, so $F(H)=3$. Thus $F(Y'_m)=d$. In fact the replacement of $D(3)$ by $H$ preserves every three-leg quantum functional while adding four successes. Positivity follows from the same cubic identity as before.

For each compatible planar functional, coordinate restriction to the first diagonal block gives $5m+3\le\phi(Y'_m)$. Writing each support point separately gives $\phi(Y'_m)\le3k$, since a sum is a restriction of a block sum. These bounds give $P(Y'_m)=\tfrac32\log k+O(1)$ without identifying its exact value.
\end{proof}

\paragraph{Exact conversion.}
If $(Y'_m)^{\otimes n}$ is a sum of $s_n=2^{o(n)}$ restrictions of $X_k^{\otimes b_n}$, then
$F(Y'_m)^n\le s_n F(X_k)^{b_n}$.
Consequently $\liminf b_n/n\ge P_{\rm q}(Y'_m)/P_{\rm q}(X_k)$, without an arithmetic hypothesis. This conclusion concerns exact outputs.

\begin{major}[Equal success statistics at a common length]\label{degree}
For each $n\ge1$ there are two additive tests with common closure length, $5^n$ choices per box, $6^n$ successes and all cut ranks $5^n$. In each box the success count $2^j$ occurs $\binom nj4^{n-j}$ times for $0\le j\le n$ in either test. The gap in $P_{\rm q}$ is $\tfrac n2\log_2(125/108)$. Under the planar axioms the gap in $P$ is at least this large.
\end{major}
\begin{proof}
Use the $k=2$ test $X$ and put $Y_*=D(5)+e_1\otimes e_2\otimes e_3$. The lists
\[
 (0,1,4,10,11),\quad(2,0,-4,10,12),\quad(-2,-1,0,-20,-23)
\]
give precisely the five diagonal successes and $123$, as is seen by intersecting the pair sums with the negated third list. In both tests every leg has sorted counts $(2,1,1,1,1)$. A uniform law on the diagonal gives $F(Y_*)=5$.

For the planar lower bound use the standard type-class method of asymptotic tensor theory \cite{Str,CVZ}. In each leg of $Y_*^{\otimes n}$ keep the words with exactly $r$ occurrences of letter 1. A use of $123$ would increase this count on the first leg relative to the second, with no way to compensate. Hence the restriction is precisely $D(\binom nr4^{n-r})$. Choosing the largest class gives $\phi(Y_*)^n\ge5^n/(n+1)$, so $\phi(Y_*)\ge5$. This uses only coordinate projections. In particular we do not infer a one-copy restriction from a degeneration. For comparison, the Bini interpolation argument for a polynomial degeneration of degree $e$ extracts its constant term on $n$ copies from $en+1$ nonzero evaluations \cite{Bini,BCS,CJZ}.

Take the grouped $n$th powers of both tests, realized by Theorem~\ref{realize}. The degrees $2^j$ have multiplicities $\binom nj4^{n-j}$ in each leg. All ranks are $5^n$, both totals are $6^n$, and
\[
 P_{\rm q}(Y_*^{\otimes n})-P_{\rm q}(X^{\otimes n})
 =\tfrac n2\log_2(125/108).
\]
The bound on every $\phi(Y_*)$ proves the planar assertion.
\end{proof}

\paragraph{What is matched.}
For a free Boolean support the row Gram matrix of a flattening is diagonal with the degrees on its diagonal. Thus equality of the singular spectra follows automatically. Such spectra concern unitary changes of coordinates, whereas the quantum functional optimizes over an orbit closure \cite{WDGC,DVC,CVZ}. The counts here refer to actual tangle choices.

\section{Conversion with two errors}
We return to the original pair $X,Y=D(d)$ of Theorem~\ref{main}. Projection onto a smaller diagonal block of an equal-count target can lose an exponential factor in the relative Frobenius error on powers. No such projection is used here.

A restriction means applying one linear map per input leg. Tensor
powers have a direct topological interpretation here. Form independent
copies of the diagram, joining their exterior return arcs by connected
sum along disjoint connecting bands. One can place boxes successively
along a line and join adjacent exposed arcs in the empty gaps using
lattice rectangles. A separating sphere meeting a band twice recovers
the two summands. Since every output is a knot, their sum is trivial
exactly when every summand is trivial. Grouping corresponding inputs
therefore gives the tensor power of the unknot test. Each grouped
input may occupy several disjoint boxes.

\paragraph{Precise external estimate.}
Here is the unit-triangle specialization of \cite[Theorem~1.1]{ATG}.
Let $D$ be a product of shared indices with $N_D$ entries including
zeros. Suppose $D=Z+G+E$ with entries of $Z$ in $2^{-b}\mathbb Z$
and of $G$ in $2^q\mathbb Z$, for integers $b\ge0$, $q\ge1$. Put
\[
 \alpha=\log_2(1+3\|E\|_F/\|D\|_F),\qquad \beta=b/(b+q).
\]
For $\alpha+\beta<1$ the cited bound is
\[
 (1-\alpha-\beta)\bigl(P(D)-P(Z)\bigr)
 \le(\alpha+\beta)\log_2 N_D+\tfrac32\log_2 3 .
\]
There is no size bound on $G$. The norm constraint concerns $E$
alone. This is the estimate used for three inputs.

\begin{major}[Conversion bound]\label{conversion}
Fix $k$ and the arrays in Theorem~\ref{main}. Assume
\cite[Theorem~1.1 and Corollary~1.2]{ATG}. Suppose
\[
 Y^{\otimes n}=Z_n+G_n+E_n,\qquad
 Z_n\in2^{-b_n}\mathbb Z,\quad G_n\in2^{q_n}\mathbb Z
 \quad\text{entrywise},
\]
where $b_n\ge0,q_n\ge1$ are integers, $b_n/q_n\to0$ and
$\|E_n\|_F/d^{n/2}\to0$. If $Z_n$ is a sum of $2^{o(n)}$
restrictions of $X^{\otimes m_n}$, then
\[
 \liminf_{n\to\infty}\frac{m_n}{n}
 \ge\frac{\tfrac32\log(2k+1)}{\log k+\tfrac32\log3}>1 .
\]
The lower bound tends to $3/2$ as $k\to\infty$.
\end{major}
\begin{proof}
The target is a shared index with Frobenius norm $d^{n/2}$.
Here $N_D=d^{3n}$, $P(D)=nP(Y)$ and both error parameters
tend to zero. Write $\delta_n=\alpha_n+\beta_n$. Substitution gives
\[
 (1-\delta_n)\bigl(nP(Y)-P(Z_n)\bigr)
 \le 3n\delta_n\log_2 d+\tfrac32\log_2 3.
\]
For all sufficiently large $n$, division by $n(1-\delta_n)$ gives
\[
 \frac{P(Z_n)}{n}\ge P(Y)-
 \frac{3\delta_n\log_2 d+\frac{3}{2n}\log_2 3}{1-\delta_n}.
\]
Thus $\liminf_n P(Z_n)/n\ge P(Y)$, the first assertion of
\cite[Corollary~1.2]{ATG} for this target. The source $X$ is a block
sum, so we estimate its contribution directly.
For each compatible functional, a sum of $s$ restrictions is a
restriction of the block direct sum of $s$ copies. Its logarithmic value $H_S$ is at
most $m_nP(X)+\tfrac32\log s$. This estimate is uniform, so it holds
for the supremum as well. Divide by $n$ and use Theorem~\ref{main}.
\end{proof}
At $k=2$, under the hypotheses of Theorem~\ref{conversion},
\[
 \liminf_{n\to\infty}m_n/n\ \ge\
 \frac{\tfrac32\log_2 5}{1+\tfrac32\log_2 3}=1.0312\ldots .
\]
Thus even a sequence with $m_n=n+o(n)$ is ruled out in this model.

The conversion uses abstract linear maps. A BFACF path is a different
operation. The bound does not assert a lower bound on move count or
on the length of an isotopy.

\section{Rank and the arithmetic merge profile}
Fix two polygons and put $L_0=\max\{\ell(P),\ell(Q)\}$. For each
integer $L\ge L_0$ use the two-column tensor
\[
 C_L(P,Q)=e_0\otimes q_L[P]+e_1\otimes q_L[Q]
 \ \in\ \Q^2\otimes\B_L .
\]
We use component coordinates for rows and input coordinates for
columns. 
\begin{prop}[III. Rank characterization of knot equivalence]\label{ranktest}
For the two-column experiment,
\[
 P\simeq Q\iff \lim_{L\to\infty}\operatorname{rank}C_L(P,Q)=1,
 \qquad
 \mu(P,Q)=\min\{L\ge L_0:\operatorname{rank} C_L(P,Q)=1\}.
\]
\end{prop}
\begin{proof}
The two columns are component basis vectors. They are independent
until the first cap that joins $P$ to $Q$, and identical thereafter
by Proposition~\ref{basic}. Thus the rank is either constantly two or
eventually one, including the case of equality at the initial cap.
A finite joining cap exists precisely for isotopic polygons.
\end{proof}

\paragraph{Reading the ranks.}
For the two closed inputs in Figure~\ref{faces}, retain only occupied
output rows. In column order $P,Q$ the two matrices are
\[
 M_4=\begin{pmatrix}1&0\\0&1\end{pmatrix},
 \qquad M_6=\begin{pmatrix}1&1\end{pmatrix}.
\]
On the span of the two occupied rows at cap four, the transition to cap six sends $(x,y)$ to $x+y$. Its kernel is $\Q(1,-1)$ and its image has dimension one. Rank--nullity explains why exactly one dimension disappears: the relation kills the distinction between the two squares while retaining their common class.
For a concrete two-column experiment, take the frozen length-64
unknot with certified merge height 66 to a unit square in \cite{Oz}.
The explicit reduction in \cite[Sec.~11, p.~19]{Oz} gives a path of peak 66. For clarity, the height is unchanged if computed in the proper-cubic quotient. Projection to it preserves lengths and takes paths to walks. Conversely a quotient path lifts step by step from any chosen representative: rotate the next move to match the current polygon. The endpoint is a unit square in some coordinate plane. All such squares merge by cap six: expand a square to the boundary of two adjacent perpendicular faces, then contract across the first face. Thus the height is also 66 modulo translations alone. The two columns have rank two at 64 and one at 66.

At two points one unit apart we need only monotonicity under local linear maps and the normalization $H_{\{a,b\}}(I_r)=\log_2 r$. We extend scalars to $\mathbb C$ for this calculation.
Return to the comparison tensor $C_L(P,Q)$ of
Proposition~\ref{ranktest}. Place its legs at two planar points $a,b$
one unit apart. For a compatible system as in Section~\ref{sep},
define the arithmetic merge profile by
$a_L(P,Q)=H_{\{a,b\}}(C_L(P,Q))$.

\begin{prop}[IV. Spectral characterization of knot equivalence]\label{spectest}
Every such system gives the same profile,
\[
 a_L(P,Q)=\log_2\operatorname{rank}C_L(P,Q)
 =\begin{cases}1&L<\mu(P,Q),\\0&L\ge\mu(P,Q).\end{cases}
\]
Hence $P\simeq Q$ if and only if $\lim_{L\to\infty}a_L(P,Q)=0$,
and $\mu(P,Q)=\min\{L\ge L_0:a_L(P,Q)=0\}$.
\end{prop}
\begin{proof}
A matrix of positive rank $r$ and the shared index $I_r$ restrict
to one another over $\mathbb C$ by row and column reduction.
Monotonicity in both directions and the shared-index normalization
give $\log_2 r$. Apply Proposition~\ref{ranktest}.
\end{proof}
This computation uses only the ordinary spectral axioms. For the
arithmetic step we retain the original component coordinates, since
general changes of basis can destroy divisibility.

\subsection{Arithmetic approximation and merge heights}\label{profile}
\paragraph{Approximation at a fixed cap.}
For a nonzero integral matrix $D$, call a sequence admissible if
\[
 D^{\otimes n}=Z_n+G_n+E_n,\qquad
 Z_n\in 2^{-b_n}\mathbb Z,\qquad G_n\in 2^{q_n}\mathbb Z
 \quad\text{entrywise},
\]
where $b_n\ge0$ and $q_n\ge1$ are integers,
$b_n/q_n\to0$ and $\|E_n\|_F/\|D\|_F^n\to0$.
Call $D$ arithmetically trivial if some admissible sequence satisfies
$\operatorname{rank} Z_n=2^{o(n)}$. The order of quantifiers is
important. We choose $L$ before sending $n$ to infinity.

\begin{theorem}[V. Arithmetic approximation criterion]\label{arith}
Assume the two-point case of \cite[Theorem~1.1 and Corollary~1.2]{ATG}.
For each fixed cap put $D=C_L(P,Q)$. Taking the infimum over all
admissible sequences for $D$, we have
\[
 \inf_{\rm adm}\liminf_{n\to\infty}\frac{\log_2\operatorname{rank}Z_n}{n}
 =a_L(P,Q)=
 \begin{cases}
  1 & L<\mu(P,Q),\\
  0 & L\ge\mu(P,Q).
 \end{cases}
\]
Consequently
\[
 \mu(P,Q)=\min\{L\ge L_0:C_L(P,Q)
                  \text{ is arithmetically trivial}\}.
\]
In particular, ambient isotopy is equivalent both to eventual
vanishing of the profile and to arithmetic triviality at some cap.
\end{theorem}
\begin{proof}
By Proposition~\ref{spectest} it suffices to compute the optimal rate in the two cases. When the columns differ, projecting onto their two occupied rows
in input order gives $I_2$. Apply the tensor power of this coordinate
projection to the decomposition. It preserves the entry conditions,
does not increase the error norm or rank, and preserves the target
norm $2^{n/2}$. The two-point bound for $I_2^{\otimes n}$ therefore
gives a lower rate of one. The $2^n$ columns give the matching
upper bound.

When the columns agree, the exact sequence $Z_n=D^{\otimes n}$
has rank one. For an arbitrary admissible sequence, projection
onto the single occupied row does not control extra rows of $Z_n$.
Nevertheless $Z_n$ cannot vanish for large $n$. Otherwise each
of the $2^n$ target ones differs from an even integer by at least
one, contradicting the relative norm condition. Thus the optimal
rate is zero. Proposition~\ref{basic} identifies the transition cap
and Theorem~\ref{local} gives the isotopy assertion.
\end{proof}

For integral approximants Proposition~\ref{integral} will also prove this criterion without the two-point estimate. If $E_n=0$, the projected matrix $I_{2^n}-G_n$ is the identity modulo two and has full rank. A small real Frobenius error does not give this congruence. This is why the two-error argument quotes an additional estimate.

\paragraph{Examples and the role of the cap.}
For the squares of Figure~\ref{faces} the profile drops from one to
zero at six. For a unit square and any lattice trefoil it remains
one at every common cap, since a trefoil is nontrivial. In particular
it remains one starting at cap 24 for a 24-edge trefoil.
The first comparison depends on the convention that rotations
are retained. The second survives even if proper rotations are
identified.

\begin{center}
\begin{tikzpicture}[x=.85cm,y=.82cm,thick,>=stealth]
\foreach \x/\lab in {0/{Two squares},8/{Square and trefoil}}{
\begin{scope}[shift={(\x,0)}]
\draw[->] (0,0)--(5.6,0) node[right] {$L$};
\draw[->] (0,0)--(0,1.85) node[above] {$a_L$};
\node[left] at (0,1.25) {$1$};
\node[left] at (0,0) {$0$};
\node at (3,2.05) {\small \lab};
\end{scope}}
\draw[accent,dashed] (.65,1.25)--(2,1.25)--(2,0)--(5,0);
\foreach \x/\l in {.65/4,2/6,3.35/8,4.7/10}{
\node[below] at (\x,0) {\small $\l$};}
\fill[accent] (.65,1.25) circle(2.5pt);
\foreach \x in {2,3.35,4.7}{\fill[accent] (\x,0) circle(2.5pt);}
\draw[warm,->] (8.65,1.25)--(13.4,1.25);
\foreach \x/\l in {8.65/24,10/26,11.35/28,12.7/30}{
\fill[warm] (\x,1.25) circle(2.5pt);
\node[below] at (\x,0) {\small $\l$};}
\end{tikzpicture}

\small Profiles at even caps. The horizontal scales start at different lengths.
\end{center}

\section{Shannon entropy with repeated closures}\label{shannon}
Let $D$ be any nonempty finite matrix whose columns are standard basis vectors. Our principal example is the output flattening of $\G_L$ with $N=|S|$ columns, one per input tuple. Write $p_i=m_i/N$ for the positive frequencies of occupied rows, where $m_i$ is the number of columns equal to the $i$th occupied basis vector. Use the admissibility conditions of Section~\ref{profile} in these coordinates. In general $N$ denotes the number of columns.

\begin{major}[Arithmetic rate of a closure family]\label{entropy}
The infimum below is at most $H(p)$ unconditionally. Assuming the two-point estimate of Theorem~\ref{arith} for the reverse inequality, we have
\[
 \inf_{\rm adm}\liminf_{n\to\infty}
 \frac1n\log_2\operatorname{rank} Z_n
 =H(p)=-\sum_i p_i\log_2 p_i.
\]
For the infimum restricted to integral approximants, Proposition~\ref{integral} removes the two-point assumption.
\end{major}
\begin{proof}
Each column of $D^{\otimes n}$ is a basis vector indexed by an output word $w$. Its multiplicity is $N^n p^{\otimes n}(w)$. Take the set $A_n$ of words satisfying
\[
 |{-}n^{-1}\log_2 p^{\otimes n}(w)-H(p)|\le n^{-1/4}.
\]
As in the typical-set argument \cite{CT}, its probability tends to one by Chebyshev's inequality applied to the sum of the independent information variables. Retain just these rows, setting the others to zero. The squared relative error is the discarded probability, and the rank is at most $2^{n(H(p)+n^{-1/4})}$. Take $G_n=0$, $b_n=0$, $q_n=1$.

Conversely, fix any admissible approximation. Let $e_w$ be the mean squared column error of $E_n$ over columns with word $w$. Then $\sum_w p^{\otimes n}(w)e_w=\eta_n=\|E_n\|_F^2/N^n=o(1)$. Here $\|D^{\otimes n}\|_F^2=N^n$ since each column contains exactly one unit entry.

\smallskip\noindent\emph{Selection.} Within $A_n$ retain words with $e_w\le\sqrt{\eta_n}+1/n$. By Markov's inequality the excluded mass inside $A_n$ is at most $\eta_n/(\sqrt{\eta_n}+1/n)\le\sqrt{\eta_n}$. Thus the retained mass is $1-o(1)$, so their number $u_n$ is at least
$(1-o(1))2^{n(H(p)-n^{-1/4})}$. For each such word choose one column with squared error at most $e_w$. Project onto those columns and the corresponding rows in matching order. The target becomes $I_{u_n}$, the entry conditions survive, and the squared error is at most $u_n(\sqrt{\eta_n}+1/n)$. Projection cannot increase rank. If $H(p)=0$, eventual nonvanishing follows from the parity argument in Theorem~\ref{arith}, since the target has $N^n$ unit entries. 
\smallskip\noindent\emph{The arithmetic step for $H(p)>0$.} Retain only the first $2^{j_n}$ selected pairs, where $j_n=\lfloor\log_2 u_n\rfloor$. The target is $I_2^{\otimes j_n}$ and the relative squared error is at most $2(\sqrt{\eta_n}+1/n)$. As $j_n\ge nH(p)-o(n)$, the two-point estimate gives
$\log_2\operatorname{rank} Z_n\ge j_n-o(j_n)\ge nH(p)-o(n)$.
Indeed, if this failed on a subsequence, pass to strictly increasing $j_n$ and insert exact approximations at missing powers to contradict the identity bound of Theorem~\ref{arith}.
\end{proof}

\begin{prop}[Integral approximations]\label{integral}
For admissible sequences with $b_n=0$, the infimum in Theorem~\ref{entropy} equals $H(p)$ unconditionally, even with unbounded divisible errors.
\end{prop}
\begin{proof}
The typical-row construction above is integral. For the reverse inequality use the same selection of $u_n$ columns, which requires only averaging. Since $D^{\otimes n},Z_n,G_n$ are integral, so is $E_n$. Every selected column of $E_n$ has squared norm less than one for large $n$, hence vanishes. The selected square submatrix of $Z_n$ is therefore $I_{u_n}$ modulo two. Its determinant is odd, so its complex rank is $u_n$. The bound on $u_n$ gives the claim, including $H(p)=0$.
\end{proof}

\paragraph{Remark on mergers.}
Write $C_L$ here for the random output component of a uniform input. For $M\ge L$ the component $C_M$ is a function of $C_L$. The chain rule gives
$H(C_L)-H(C_M)=H(C_L\mid C_M)$. If only two masses $x,y$ merge, the loss is $(x+y)H_2(x/(x+y))$, where $H_2(u)=H(u,1-u)$. With one representative per component at a fixed cap the rate is $\log_2 r_L$. The chain rule above keeps the original input distribution fixed.

\paragraph{A nonuniform lattice example.}
Take as three equally likely closed inputs the two squares of Figure~\ref{faces} and the frozen unknot of \cite{Oz} used above. At cap 64 and at cap 66 the occupied rows are respectively
\[
 D_{64}=\begin{pmatrix}1&1&0\\0&0&1\end{pmatrix},\qquad
 D_{66}=\begin{pmatrix}1&1&1\end{pmatrix}.
\]
The rate falls from $\log_2 3-2/3$ to zero. Reducing to representatives at cap 64 would give one bit. This example uses the matrix statement for a family of closed inputs, with no assumption on tangle boxes.

\section{Multiplicity and the length generating function}\label{outlook}
For each occupied local class $a$ in box $i$ define
$f_{i,a}(z)=\sum_{t\in S_i\cap a}z^{\len(t)}$.
Write $\bar T_K$ for the reduced scalar test of
Proposition~\ref{slices}. Grouping the input sum by classes gives
\[
 \sum_{s\in S} \mathbf1_{[\Gamma(s)]_{\rm knot}=K}
 z^{\len(\Gamma(s))}
 = z^c\sum_{a_1,\ldots,a_r}
 \bar T_K(a_1,\ldots,a_r)\prod_i f_{i,a_i}(z).
\]
This counts tuples with multiplicity. Counting distinct translation
classes requires controlling the number of presentations. The formula
explains how the spectral value can stay fixed while the polynomial
changes.

For comparison, let $\Omega_n$ be the sum of all translation classes
of length $n$ in $\V_n$. In the unrestricted quotient,
\[
 \sum_{n\ge0}q_\infty(\Omega_n)z^n
 =\sum_{n\ge0}\left(\sum_K p_n(K)e_K\right)z^n .
\]
Each coefficient has finite support. With $\log 0=-\infty$, the
radius of the coordinate indexed by $K$ is
\[
 R_K=2^{-\limsup_n n^{-1}\log_2 p_n(K)}.
\]
Equality of these radii is the exponential knot entropy question.
The spectral separation above leaves the multiplicity polynomials
uncontrolled and does not settle that question.

\paragraph{Continuous realizations.}
To realize the same tests in a ropelength filtration, round the corners of each local choice and of the common connectors in small disjoint neighborhoods, keeping straight collars. One radius works for the finite experiment. The resulting embedded $C^{1,1}$ curves have a positive common lower bound on thickness, so one dilation gives thickness at least one and a finite common length cap. The Boolean closure table is unchanged. This argument gives no identification of continuous path components with capped BFACF components.

\section{Further questions}
\paragraph{A diagonal observation.}
For $Y=D(d)$ only, sample uniformly among its $d$ successes. If $m_C$ successes reach $C$, write $p_C=m_C/d$ on occupied components. Then $\log_2 r_L^U=H_0(p)$ and the integral approximation rate on these columns is $H_1(p)=H(p)$. Since each component array is itself diagonal,
\[
 \max_C P_{\rm q}(T_{L,C})=\tfrac32(\log_2 d-H_\infty(p)),
 \qquad H_\infty(p)=-\log_2\max_C p_C .
\]
The same identity holds for $P$ under the planar axioms. A general component support need not be diagonal, so its size alone does not determine its spectral value.

\paragraph{Three problems.}
First, for a fixed pairing, when can a finite collection of external
tests certify distinct local components at a prescribed cap by the
bound following Theorem~\ref{merge}? Second, for a fixed nontrivial target admitting an essential Conway sphere, can one obtain separation with equal success totals and equal local lengths while requiring a prescribed sphere to be essential in each successful exterior? An unknot target cannot meet this condition: a four-punctured sphere cannot inject its nonabelian fundamental group into the fundamental group of a solid torus. Third, which families of closures admit a uniform bound
on presentation multiplicities and a comparison of the local weight
polynomials for two targets? This would connect the filtered tensor
to enumeration.

\subsection{Can tensor restriction classify knots without a move quotient?}
Theorem~\ref{arith} assumes the component basis is available.
There is a simple obstruction to omitting it. Embed any two finite
edge states in the same finite product using vacuum factors.
Independent bit swaps on the edges of their symmetric difference
identify the two tensors by invertible local maps. Even a trefoil
and a square become equivalent. All these product states have rank
one across every cut.

\paragraph{Classification problem.}
Construct a finite tensor $\mathcal T(P)$ from local incidence data
with a fixed rule for grouping and marking the legs, without computing
a knot type or a BFACF component. Can one arrange that
\[
 P\simeq Q\quad\Longleftrightarrow\quad
 \mathcal T(P)\preceq\mathcal T(Q)
 \ \text{and}\ \mathcal T(Q)\preceq\mathcal T(P)?
\]
One may separately ask for mutual asymptotic restriction (each
$n$th power obtained from $n+o(n)$ copies of the other), or equality
of all compatible spectral values at all placements. These are
distinct proposed criteria. We claim no converse from equality of
spectral values. Any stabilization must specify the permitted
ancillary tensors in advance.

\paragraph{Marked exteriors.}
Can a state sum on a triangulated knot exterior retain its meridian under tensor restriction? Classical finite-group representation counts already glue by summing over matching boundary data for a connected separating interface with a common base point. A nonseparating cut calls for a trace with the gluing identification and the appropriate boundary transport data. Neither operation alone recovers the marked exterior or detects a BFACF length budget.

\paragraph{Scope and dependence on arithmetic tensor geometry.}
Proposition~\ref{basic} uses the full move graph and gives no efficient finite test for knot equivalence. The two-point estimate of \cite{ATG} enters only the lower bounds for general dyadic approximants in Theorems~\ref{arith} and~\ref{entropy}. Theorem~\ref{conversion} uses the two-error estimate at the unit equilateral triangle. All assertions about the planar supremum $P$, including those in Theorems~\ref{main}, \ref{equal} and~\ref{degree}, assume the existence of the compatible systems in \cite[Theorem~1.1]{ATG}. The quantum-functional results and Proposition~\ref{integral} are unconditional.

\paragraph{Acknowledgments.}
The author used ChatGPT to assist with mathematical formulation, proof development, drafting and figure preparation, and Claude to help check the arguments in version~3.

\end{document}